\documentclass[11pt,letterpaper]{article}

\usepackage[letterpaper,hmargin=1in,vmargin=.87in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{microtype,enumitem,indentfirst}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Bowditch's question and Goldman's ergodicity conjecture for closed surfaces}}
\setlist[enumerate,1]{label=(\arabic*),leftmargin=2.5em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\PSL}{\mathrm{PSL}(2,\R)}
\newcommand{\Mod}{\mathit{Mod}}
\newcommand{\HH}{\mathbb H^2}
\allowdisplaybreaks[1]
\begin{document}

\begin{center}
{\Large\bfseries Bowditch's question and Goldman's ergodicity conjecture\\for closed surfaces\par}
\vspace{.55em}
{Viraj Joshi, Inyoung Ryu, and Tian Yang}
\end{center}

\begin{abstract}
Let $\Sigma$ be a connected, closed and oriented surface of genus $g\geqslant 3$. We show that
for each $\PSL$-representation of $\pi_1(\Sigma)$ of Euler class $n$ with $|n|\leqslant 2g-3$,
there is an essential simple closed curve on $\Sigma$ whose image is non-hyperbolic. Together
with the results of March\'e and Wolff, this implies that the mapping class group action on
the space of non-elementary $\PSL$-characters of Euler class $n$ is ergodic.
For $g=2$, March\'e and Wolff proved the first assertion and showed that the action is
ergodic for $n=\pm 1$ and, for $n=0$, on each of the two connected components.
\end{abstract}

{\small\tableofcontents}

\section{Introduction}

Let $\Sigma$ be a connected, closed and oriented surface of genus $g\geqslant 2$. A
representation $\rho\colon\pi_1(\Sigma)\to\PSL$ is \emph{non-elementary} if the image of
$\rho$ is Zariski dense in $\PSL$. For $n\in\mathbb Z$, let $\mathcal M_n(\Sigma)$ be the
space of conjugacy classes of non-elementary representations of $\pi_1(\Sigma)$ into $\PSL$ of
Euler class $n$. We use the convention that the Euler class of the holonomy representation of
an oriented uniformization of $\Sigma$ equals $-\chi(\Sigma)$.

The orientation preserving mapping class group $\Mod(\Sigma)$ acts on $\mathcal M_n(\Sigma)$
by change of marking, preserving the measure induced by the symplectic form of
Goldman\,\cite{Gform}. Goldman\,\cite[Conjecture~3.1]{Gconj} conjectured that the action is
ergodic for each $n$ with $|n|<-\chi(\Sigma)$. For surfaces of genus two, March\'e and
Wolff\,\cite[Proposition~1.1 and Theorem~1.5]{MW} showed that the action is ergodic for
$n=\pm 1$ and that $\mathcal M_0(\Sigma)$ is the disjoint union of two
$\Mod(\Sigma)$-invariant open subsets of positive measure. These two subsets are
distinguished by whether the isometry realizing the hyperelliptic involution preserves or
reverses the orientation of $\HH$. March\'e and Wolff\,\cite[Section~1.2 and Theorem~1.4]{MW2}
further showed that these are the two connected components of $\mathcal M_0(\Sigma)$ and
that the action on each of them is ergodic. For surfaces of higher genus, we prove the following theorem.

\begin{theorem}\label{main}
Let $\Sigma$ be a connected, closed and oriented surface of genus $g\geqslant 3$ and let
$n\in\mathbb Z$ with $|n|\leqslant 2g-3$. Then the action of $\Mod(\Sigma)$ on
$\mathcal M_n(\Sigma)$ is ergodic.
\end{theorem}

A question of Bowditch\,\cite[Question~C]{B} asks whether a non-Fuchsian representation of a
closed surface group into $\PSL$ sends some essential simple closed curve to a non-hyperbolic
element. March\'e and Wolff\,\cite[Theorem~1.3]{MW2} answered this question affirmatively
for $g=2$. We have the following result.

\begin{theorem}\label{bow}
Let $\rho\colon\pi_1(\Sigma)\to\PSL$ be a representation of Euler class $n$ with $|n|\leqslant
2g-3$. Then there is an essential simple closed curve $a$ on $\Sigma$ such that $\rho(a)$ is
elliptic, parabolic or the identity.
\end{theorem}

We learned from J.~Souto\,\cite{S} that for $n=0$ an ingenious use of energy minimization and
harmonic differentials gives an affirmative answer to Bowditch's question and hence, for
$g\geqslant 3$, a proof of Goldman's ergodicity conjecture. For $g\geqslant 3$ and
$0<|n|\leqslant g-1$, branched developing maps and positive closed currents on the moduli
space of curves were used in\,\cite[Theorem~1.1]{W} to show that almost every character in
$\mathcal M_n(\Sigma)$ gives an affirmative answer to Bowditch's question, proving Goldman's
conjecture in this range. In this article, following the idea suggested to us in\,\cite{S},
we minimize the energy of equivariant maps and study how the energies of harmonic
differentials vary under the splitting of a branch point or a cusp. In this way, we give
an affirmative answer to Bowditch's question for every representation with
$|n|\leqslant 2g-3$. Our approach differs from those used to obtain previous partial results and provides a uniform treatment of all non-Teichm\"uller components.
\smallskip

Throughout this article, we consider closed curves up to free homotopy and assume that an
elliptic element is non-trivial.

\begin{proof}[Proof of Theorem~\ref{main}]
By March\'e and Wolff\,\cite[Theorem~1.6]{MW}, the action of $\Mod(\Sigma)$ on the subset of
$\mathcal M_n(\Sigma)$ consisting of the conjugacy classes of representations sending some
essential simple closed curve to a non-hyperbolic element is ergodic. By Theorem~\ref{bow},
this subset equals $\mathcal M_n(\Sigma)$.
\end{proof}

\paragraph{Outline of the proof of Theorem~\ref{bow}.}

A representation of $\pi_1(\Sigma)$ into $\PSL$ is \emph{totally hyperbolic} if it sends every
essential simple closed curve on $\Sigma$ to a hyperbolic element. Fix $n$ as in
Theorem~\ref{bow} and let $\Omega$ be the set of conjugacy classes of totally hyperbolic
representations of Euler class $n$. We will prove Theorem~\ref{bow} by contradiction. Suppose
that $\Omega$ is non-empty.

The argument is the same for all $n$. In Section~\ref{minimizing}, we take the infimum of the Dirichlet energies of
$\rho$-equivariant maps over all $[\rho]\in\Omega$ and all conformal structures on $\Sigma$.
We show that, after cutting $\Sigma$ along a possibly empty collection of simple closed
curves, the limiting representation on each component is either trivial or the holonomy of a
complete branched hyperbolic metric after filling in the ends with trivial holonomy. Moreover,
the sum of the areas of these metrics equals the infimum. We use the equality of the
infima of the energy and of the unsigned area both to glue the maps and to prove
that their limits are weakly conformal.

In Section~\ref{sec:harmonic}, we first maximize the number of cutting curves and then the
number of ends with trivial limiting holonomy. We show that the resulting metrics have no
branch points. For a component of positive genus we consider the harmonic representatives of
integral cohomology classes on its compactification. The use of integral classes is motivated
by the work of Faraco and Gupta\,\cite{FG} on discrete representations. For a component of
genus zero we consider a harmonic function with logarithmic singularities at two punctures.
The key observation is that the same variation of the conformal structure can be used to split
a branch point and to split a cusp. In both cases a calculation of periods and
the strong maximum principle show that a local extremum of the energy forces
the differential to vanish at the point being split. We use the latter splitting in Section~\ref{one} to study the
degeneration of metrics with one simple branch point.

Among the decompositions without branch points we choose one with the largest number of cusps
and, subject to this condition, the smallest number of pairs of pants with trivial limiting
representation. In Section~\ref{last}, by changing the cutting curves, we show that the
limiting representation on the other side of each cusp is also non-trivial.

It remains to show that no end is filled in. This is the content of
Proposition~\ref{prop:smallmarks} in Section~\ref{sec:smallmarks}. Suppose the holonomy of
an end tends to the identity. Let $\delta_i$ be the norm of its logarithm and $d_i$ the
maximum distance of the images of the other generators from their limits. For suitable
$\varepsilon_i>0$ tending to zero, we choose cuts and markings so that
$\delta_i+\varepsilon_i d_i$ is within $o(\delta_i)$ of its infimum. By point pushes and
Dehn twists, possibly changing the cuts, we can halve $\delta_i$ while increasing $d_i$
by at most $C\delta_i$, a contradiction. It follows that all the
limiting representations are holonomies of ordinary uniformizations with the same orientation.
By the additivity of the relative Euler class, $|n|=-\chi(\Sigma)$, contradicting the
assumption on $n$.

\section{Preliminary}

\subsection{The relative Euler classes}

Suppose that we cut $\Sigma$ along a collection of disjoint, pairwise non-isotopic essential
simple closed curves. We regard the boundary components of each component of the resulting
surface as ends. We orient the peripheral elements so that the surface is on their right. A
parabolic element of $\PSL$ is \emph{positive} if it is conjugate to $z\mapsto z+1$.

We recall the definition of the relative Euler class for a representation sending each
peripheral element to a hyperbolic element, a parabolic element or the identity. The universal
covering group of $\PSL$ acts on the universal cover of the ideal circle of $\HH$, which we
identify with $\R$ with deck transformation $x\mapsto x+1$. For each peripheral element, the
image has a unique lift fixing a point of $\R$, called its \emph{preferred lift}.

In the standard presentation of the fundamental group, take arbitrary lifts of the images of
the handle generators and the preferred lifts of the images of the peripheral elements.
Evaluating the relation on these lifts gives a power of the generator of the center. The
exponent, with the sign convention in the introduction, is the relative Euler class of the
representation. Indeed, by following a lift along the boundary of a fundamental polygon, one
sees that this integer is the obstruction to extending the sections of the flat circle bundle
given by the peripheral fixed points.

The preferred lifts vary continuously, including when the image of a peripheral element tends
to the identity. Indeed, for a convergent sequence of peripheral images choose lifts converging
to a lift of the limit. The preferred lifts differ from these lifts by bounded integral
translations, since each fixes a point in $[0,1]$ and the chosen lifts are uniformly bounded
on this interval. Thus every subsequence has a further subsequence converging to a lift
fixing a point of $[0,1]$, necessarily the preferred lift of the limit. It follows that the
relative Euler class is locally constant.
The preferred lifts project to the lifts of positive trace in $\mathrm{SL}(2,\R)$, and the
relation evaluated on the corresponding matrix lifts equals $(-1)^n I$ if the relative Euler
class equals $n$.

If the image of a cutting curve is hyperbolic, then the two preferred lifts along the curve
are inverse to each other up to conjugation. Hence the relative Euler class is additive under
cutting along such curves. Filling in an end with trivial holonomy does not change the
relative Euler class. By identifying the ideal circle with the circle of tangent directions
and using the trivializations along the horocycles or geodesic boundaries, the relative Euler
class of an oriented uniformization equals the negative of the Euler characteristic.
Conjugation by an orientation reversing isometry of $\HH$ changes the sign of the relative
Euler class.

\subsection{The one-hole torus}

We recall the following trace estimate for the one-hole torus. We include the proof using the
trace reduction of Goldman\,\cite{G}.

\begin{lemma}\label{lem:trace-gap}
Let $[\rho]\in\Omega$ and let $a$ and $b$ be two simple closed curves on $\Sigma$ intersecting
transversely at one point. Taking the intersection point as the base point, let $A$ and $B$ be
arbitrary lifts of $\rho(a)$ and $\rho(b)$ to $\mathrm{SL}(2,\R)$, respectively. Then
\[
 \operatorname{tr}[A,B]<-2 \qquad\text{or}\qquad \operatorname{tr}[A,B]>18.
\]
\end{lemma}

\begin{proof}
A regular neighborhood of $a\cup b$ is a one-hole torus whose boundary is represented by
$[a,b]$ up to conjugation and inversion. Since $[\rho]\in\Omega$, the image of the boundary is
hyperbolic. By the definition of the relative Euler class, the sign of
$\operatorname{tr}[A,B]$ is $(-1)^e$, where $e$ is the relative Euler class of the restriction
of $\rho$ to the one-hole torus.

It suffices to consider the case where $\operatorname{tr}[A,B]>2$. Let $x,y,z$ be the absolute
values of the traces of $A,B,AB$, respectively. Since $a,b,ab$ are represented by essential
simple closed curves, $x,y,z>2$. If the product of the three traces is negative, then by the
trace identity
\[
 \operatorname{tr}[A,B]=x^2+y^2+z^2+xyz-2>18.
\]

Suppose that the product is positive. By changing the lifts and permuting the three curves, we
may assume that the traces are positive and $x\leqslant y\leqslant z$. We may replace $z$ by
$xy-z$ since
\[
 \operatorname{tr}(AB^{-1})=\operatorname{tr}A\operatorname{tr}B-\operatorname{tr}(AB).
\]
Indeed, $a,b,(ab)^{-1}$ have product one and any two of them generate the fundamental group of
the one-hole torus. Permuting the curves and making the above replacement give triples of
simple closed curves intersecting pairwise once and preserve the commutator trace.

By the trace identity, $\operatorname{tr}[A,B]=x^2+y^2+z^2-xyz-2$. Since
\[
 x^2+(2-x)y^2-2\leqslant x^2(3-x)-2\leqslant 2,
\]
we have
\[
 (z-y)(z+y-xy)\geqslant\operatorname{tr}[A,B]-2>0.
\]
Both factors are positive. Therefore
\[
 2z-xy\geqslant 2\sqrt{\operatorname{tr}[A,B]-2}.
\]
As long as $xy-z$ is positive, the sum of the three absolute values decreases by at least the
positive constant on the right hand side. Since $|xy-z|>2$, after finitely many steps the
product of the three traces is negative. The result follows from the first case.
\end{proof}

In particular, the commutator trace in Lemma~\ref{lem:trace-gap} cannot tend to $2$. We will
also use this observation when two boundary components are the two copies of the same cutting
curve. Join them by a simple arc. After sliding one endpoint along the boundary, the arc
closes up to a simple closed curve intersecting the cutting curve once. If $B$ is the positive
trace lift for the first boundary component and $F$ is a lift for the closed curve, then the
two boundary lifts based along the arc are $B$ and $FB^{-1}F^{-1}$. Their product is the
commutator $[B,F]$.

\subsection{Limits of representations}\label{restr}

In the rest of the article, we consider the surfaces obtained by cutting before making any
further identifications of their boundary components. By incompressibility and the pairwise
non-isotopy of the cutting curves, an essential non-peripheral simple closed curve on such a
surface remains essential in $\Sigma$. A regular neighborhood of two ends and an arc joining
them is understood to contain collars of the two ends. In taking products of holonomies we
include the choice of base paths. We use lifts of positive trace for hyperbolic and parabolic
elements and denote the translation length by $\ell$.

Recall that $\Omega$ is invariant under orientation preserving changes of marking. In
particular, for a sequence in $\Omega$ we may take different powers of Dehn twists at
different terms of the sequence.

We say that a representation on a surface with ends is \emph{approximable} if it is obtained
as follows. Cut $\Sigma$ along a possibly empty collection of disjoint, pairwise non-isotopic
essential simple closed curves. Take a sequence in $\Omega$ for which the translation length
of the image of each cutting curve tends to zero. On a component of the resulting surface,
suppose that after conjugation the restrictions converge on a set of generators. We take the
limiting representation, possibly filling in some of the ends with trivial limiting holonomy.
No convergence is required on the other components. We may also conjugate all the
representations by an orientation reversing isometry of $\HH$, reversing the Euler class and
all the peripheral signs. In this case we replace $n$ by $-n$ throughout the argument and
conjugate back at the end.

We will repeatedly use the fact that the same construction can be applied to a sequence of
approximable representations. Indeed, up to homeomorphisms preserving the labels of the ends,
there are only finitely many topological types of the decompositions. Passing to a
subsequence, we may fix one of them. A change of marking after filling in some ends can be
isotoped to fix the filled points and extended across the cuts. We may choose the new cutting
curves to miss the filled points and place these points in any prescribed components of the
complement.

For the $i$-th term of the sequence, choose a representation in $\Omega$ approximating the
limiting representation on the finitely many required generators in the chosen frames to
within $\frac{1}{i}$. We may also require the errors in the absolute traces of the finitely
many words under consideration and the lengths of the images of the old cutting curves to be
less than $\frac{1}{i}$. Both the words and the frames may depend on $i$. Given any
$\varepsilon_i>0$, we may further require all these errors and lengths to be less than
$\varepsilon_i$. For simultaneous limits on several components, we choose a single term
of the common approximating sequence sufficiently far out to satisfy all these requirements.

In particular, for an approximable representation the absolute trace of the image of each
simple closed curve is at least $2$. For two simple closed curves intersecting once, the trace
of the commutator belongs to
\[
 (-\infty,-2]\cup[18,\infty)
\]
by Lemma~\ref{lem:trace-gap}, since the curves may be lifted together so that they still intersect once.

\section{Minimizing the energy}\label{minimizing}

For $[\rho]\in\Omega$ and a conformal structure on $\Sigma$, let
\[
 \mathcal E(f)=\frac{1}{2}\int_\Sigma |df|^2
\]
be the energy of a $\rho$-equivariant map $f\colon\widetilde\Sigma\to\HH$.
Let $\mathcal I$ be the infimum of $\mathcal E(f)$ over all $[\rho]\in\Omega$,
all conformal structures on $\Sigma$ and all smooth $\rho$-equivariant maps
of finite energy. Such maps exist since the flat $\HH$-bundle over $\Sigma$
has contractible fiber and hence admits a smooth section.

We may equivalently minimize the unsigned area $\mathcal A(f)$, the
integral of the absolute Jacobian.
Indeed, $\mathcal A(f)\leqslant\mathcal E(f)$, with equality precisely
for weakly conformal maps. Conversely, let $h$ be the hyperbolic metric
on $\HH$ and $g$ any smooth metric on $\Sigma$. For
$g_\delta=f^*h+\delta g$ with $\delta>0$ we have
\[
 \mathcal E_{g_\delta}(f)\leqslant\operatorname{Area}(g_\delta)
 \longrightarrow\mathcal A(f)\qquad\text{as }\delta\to0.
\]
The inequality follows from $f^*h\leqslant g_\delta$.
Thus $\mathcal I\leqslant\mathcal A(f)$, also for continuous piecewise
smooth maps, since we can smooth the corresponding sections in local
charts with convergence both uniformly and in $W^{1,2}$.

In this section, we show that $\mathcal I$ is realized as a sum of areas
of branched hyperbolic metrics on surfaces obtained by cutting $\Sigma$
and filling some of the ends. We always take the conformal structure on
a punctured surface to extend across the labeled punctures.

By a \emph{branched metric} on $W$ we mean a complete hyperbolic metric of
finite area with ordinary cusps at the ends and possibly isolated branch
points. A branch point of local degree $k\geqslant 2$ has order $k-1$.
We specify the orientation of the developing map separately, so that
after a reflection if necessary the developing map is holomorphic.
By the Gauss--Bonnet formula, the area of a branched metric of total
branching order $m$ on $W$ is
\begin{equation}\label{area}
 2\pi(-\chi(W)-m).
\end{equation}

Suppose that for a multicurve on $\Sigma$ and a sequence in $\Omega$ the
following hold.
\begin{enumerate}
\item The holonomy length of each cutting curve tends to zero.
\item On each component of the cut surface, the restrictions of the
representations converge on generators in a suitable frame. The limit
is either trivial or the holonomy of a branched metric after filling
the ends with trivial limiting holonomy.
\end{enumerate}
We call this a \emph{decomposition}. We call an end with trivial limiting
holonomy an \emph{identity end} and a component with trivial limiting
representation a \emph{constant component}. The area of a constant component
is taken to be zero. We use the same sequence for all the components, but
the frames may be different. In particular, the limiting holonomies
on the two sides of a cut need not be of the same type.

\begin{proposition}\label{min}
There is a decomposition for which the sum of the areas is $\mathcal I$.
In any such decomposition, if two ordinary cusps face each other across
a cut, then their developing maps have the same orientation.
\end{proposition}

\subsection{Gluing along the cuts}

We first show that for any decomposition, the sum of the areas is at
least $\mathcal I$, with strict inequality if two ordinary cusps facing
each other have developing maps of opposite orientations.

Take the developing map on each non-constant component and a constant
map on each constant component. Truncate the cusps and remove small disks
about the filled points so that each boundary path has length at most
$\varepsilon$. On these compact cores the maps can be approximated
smoothly by maps equivariant for the representations in the sequence.
Indeed, in finitely many flat charts take the local expressions of the
limiting sections. In the hyperboloid model of $\HH$, average these
local sections using a partition of unity and project radially back to
the hyperboloid. The transition maps are linear and converge, so the
local sections to be averaged converge smoothly to the same section
in each chart.

Across a cut, put the two approximating boundary paths in a common
frame and reverse one parameter so that both are equivariant for the
same hyperbolic element. In Fermi coordinates about its axis the metric
is $dr^2+\cosh^2 r\,ds^2$. For either path
$\gamma(x)=(s(x),r(x))$, $0\leqslant x\leqslant1$, the equivariant
homotopy $(s(x),u r(x))$, $0\leqslant u\leqslant1$, from its projection
on the axis to $\gamma$ has area
\[
 \int_0^1 |s'(x)\sinh r(x)|\,dx
 \leqslant\int_0^1 |s'(x)|\cosh r(x)\,dx
 \leqslant\operatorname{length}(\gamma).
\]
Join the projected paths by interpolation on the axis, with zero area
regardless of the change of frame. This extends the maps equivariantly
over all the collars. Passing to the limit and then letting
$\varepsilon\to0$ gives the desired inequality.

Suppose now that two ordinary cusps facing each other have developing
maps of opposite orientations. Their oriented peripheral holonomies are
inverse to each other up to conjugation. We claim that we can glue the
two components along fixed horocycles with area tending to zero on the
joining cylinder.

To see this, invert the second peripheral element and choose frames at
the two ends so that both limits are the translation by one, reflecting
both frames if necessary. The two approximating hyperbolic elements have
the same translation length. In each frame, by choosing a unit attracting
eigenvector and rescaling, we can conjugate the corresponding matrix to
\[
 \begin{pmatrix}e^t&1\\0&e^{-t}\end{pmatrix}
\]
by a matrix tending to the identity. Hence we have a conjugating matrix
between the two elements tending to the identity. The given gluing matrix
differs from it by an element of the centralizer, hence by a real power
of the peripheral element. A Dehn twist supported in the collar changes
the exponent by one and leaves the core groups unchanged. Reducing the
exponent modulo one and passing to a subsequence, we may therefore
assume that the gluing matrices converge to a translation.

Take horocycles at the same fixed large height $Y$ and choose their
origins so that the limiting paths agree after reversing one parameter.
Geodesic interpolation of the approximating paths on a strip of height
one has area tending to zero. Indeed, its transverse speed tends
uniformly to zero and its tangential speed stays bounded by convexity
of the distance. We have omitted two cusp neighborhoods of area
$\frac{1}{Y}$ each. Keeping $Y$ fixed and applying the preceding
construction at all the other ends proves the strict inequality.

\subsection{The limiting maps}

\begin{proof}[Proof of Proposition~\ref{min}]
By the preceding subsection, it suffices to find a decomposition for
which the sum of the areas is at most $\mathcal I$.

No representation in $\Omega$ fixes a point of $\partial\HH$,
since otherwise all commutators would have trace two, contrary to
Lemma~\ref{lem:trace-gap}. Thus for each conformal structure there is
an equivariant harmonic map by Labourie's theorem\,\cite{Lab}. It
minimizes energy for this representation and conformal structure by
convexity along equivariant geodesic interpolations.

Take a minimizing sequence of such harmonic maps $f_i$. By compactness
of the moduli space of stable pointed curves\,\cite{HK}, after passing
to a subsequence, changing the
markings and cutting along the pinched curves, the ordinary uniformizing
metrics converge smoothly on compact subsets of the resulting punctured
surfaces. Indeed, the fiberwise hyperbolic metric is continuous away from
the nodes\,\cite[Theorem~3.6]{HK}. In convergent conformal charts where
the metric is $\lambda|dz|$, smooth convergence follows from the interior
estimates for $\Delta\log\lambda=\lambda^2$. Each pinched curve has a
cylinder of circumference one and height $L$ tending to infinity.
If the holonomy length of the curve is $\ell$, then the energy on the
cylinder is at least $\frac{L\ell^2}{2}$. Hence $\ell$ tends to zero.

In conformal coordinates the energy density for the flat metric is
subharmonic by the Bochner formula. Hence the mean value inequality
gives uniform gradient bounds on compact sets in the converging charts.
On the universal cover of each limiting component, normalize the maps
to send a fixed base point to a fixed point of $\HH$. Integrating along
paths bounds the images of compact sets and, in particular, the
displacement of this point by each generator. By properness of the action
and interior elliptic estimates, after passing to a subsequence the
representations converge on generators and the maps converge smoothly
on compact sets to equivariant harmonic maps. Exhausting the components
by compact cores shows that the sum of their energies is at most
$\mathcal I$.

Since
\[
 0\leqslant\mathcal E(f_i)-\mathcal A(f_i)
 \leqslant\mathcal E(f_i)-\mathcal I\longrightarrow0,
\]
the non-negative difference of the energy and area densities vanishes
on each limiting component. Thus the limiting maps are weakly conformal.
By the Cauchy--Riemann equations at regular points and real analyticity
in hyperbolic charts, each non-constant limiting map is holomorphic or
anti-holomorphic.

It remains to describe the ends. By finite energy, a peripheral element
has translation length zero, and by approximation its absolute trace is
at least two. Suppose first that the map is non-constant. At an identity
end, the developing map in the disk model extends across the puncture by
removability and the maximum principle. At a parabolic end, after a
reflection if necessary, take the map to be holomorphic and conjugate
the peripheral holonomy to a translation of magnitude one. Then
$\exp(2\pi i\,\mathrm{dev})$ is a bounded holomorphic function on the
punctured disk of winding number $\pm1$. Its extension must have a simple
zero, giving an ordinary cusp coordinate. It follows from these local
descriptions and compactness that there are only finitely many branch
points.

If the map is constant, the limiting representation fixes a point of
$\HH$. Choose a generating set consisting of simple and peripheral loops.
By approximation the image of each generator has absolute trace at least
two. Hence the representation is trivial.
This gives the desired decomposition, since the energy of each
non-constant limiting map equals the area of its branched metric.
\end{proof}

\subsection{Limits of branched metrics}\label{compact}

We will also need the following observation. Consider a sequence of
branched metrics of fixed topological type and total branching order $m$
with approximable holonomies. Take the ordinary uniformizations in the
same conformal classes, forgetting the branch points. By the Schwarz--Pick
lemma the branched metrics are bounded above by the ordinary ones. Thus
after changing the markings and passing to a stable limit, the holonomy
lengths of the pinched curves tend to zero. Normalize the developing
maps on each component. By normal families and the displacement bound on
generators as above, we have convergence on compact subsets of the
universal covers after passing to a subsequence. By Subsection~\ref{restr}
the limiting holonomies are approximable, so the descriptions of the
ends and constant components in the proof of Proposition~\ref{min} apply.

In this case there is no loss of area. Indeed, by Gauss--Bonnet the sum
of the ordinary areas of the limiting components equals the original
ordinary area. Exhausting the components by compact cores, we can therefore
make the ordinary area outside the cores arbitrarily small along a tail
of the sequence. The same holds for the branched metrics by Schwarz--Pick,
and on the cores we have smooth convergence. Applying~\eqref{area} after
filling the identity ends, we see that the following non-negative
integers, one for each limiting component $U$, sum to $m$.
\[
 \begin{cases}
 -\chi(U),&\text{if $U$ is constant},\\
 \#\{\text{identity ends of }U\}+\text{branching order after filling},
       &\text{otherwise}.
 \end{cases}
\]
If an ordinary cusp persists under smooth convergence, its coordinate
converges up to a factor of modulus one. Indeed, choose the frames
continuously so that the peripheral translations are all by one, and
apply Cauchy's formula to the exponentials of the developing maps on a
fixed circle about the puncture.

\section{Harmonic differentials}\label{sec:harmonic}

In this section, we use harmonic differentials to remove the branch
points in the decomposition of Proposition~\ref{min}. The key observation
is that if the energy of a differential has a local extremum under the
splitting of a branch point, then the differential vanishes at the
branch point and the energy is locally constant. We will also need the
corresponding result for the splitting of a cusp in Section~\ref{one}.

\subsection{Two energy functionals}

Let $W$ be a surface with a branched metric. After a reflection if
necessary, suppose that the developing map is holomorphic. Let $X$ be
the compact Riemann surface obtained by filling the punctures of $W$,
let $h$ be its genus and let $p_1,\ldots,p_l$ be the punctures.

If $h\geqslant1$, let $\alpha$ be the real harmonic representative of a
non-zero class in $H^1(X;\mathbb Z)$. We define its energy by
\[
 E=\int_X\alpha\wedge *\alpha.
\]
In a local deformation we always transport the integral class.

If $h=0$, fix two punctures and take a coordinate $\zeta$ on $X$ sending
them to $0$ and $\infty$, respectively. Let $u=\log|\zeta|$ and
$\alpha=du$. Then $u$ is well defined up to an additive constant.
At $p_j$ let $q_j=\exp(2\pi i\,\mathrm{dev})$ in a frame in which the
peripheral holonomy is translation by one. In particular, $|q_j|$ is
independent of the choice of such a frame. The singular part of $u$ at
$p_j$ is $a_j\log|q_j|$, where the residues at the two chosen punctures
are $1$ and $-1$, respectively, and all other residues are zero. Let
\[
 u_j=\lim_{p\to p_j}\big(u(p)-a_j\log|q_j(p)|\big).
\]
We define the logarithmic energy by $E=-2\pi\sum_j a_j u_j$. It is independent of the
additive constant. In an affine coordinate $Z$ in which the two chosen points have
finite coordinates $Z_1,Z_2$, take $\zeta=\frac{Z-Z_1}{Z-Z_2}$. Then
\begin{equation}\label{logenergy}
 E=2\pi\log\left(|Z_1-Z_2|^2\,|q_1'(Z_1)q_2'(Z_2)|\right),
\end{equation}
where we label the two chosen points first. We will use this formula when two
punctures coalesce.

In both cases let $\omega=\alpha+i*\alpha$, where $*dx=dy$ in a
conformal coordinate $x+iy$. In the logarithmic case,
$\omega=\frac{d\zeta}{\zeta}$. In either case, the real parts of the
periods of $\omega$ are fixed.

\subsection{Splitting a branch point or a cusp}\label{sec:splitvar}

Let $q$ be a branch point or a cusp and let $w$ be a coordinate centered
at $q$. For $0<t<1$ and $d\in\mathbb C$ sufficiently small, replace a
disk about $q$ by a new disk with coordinate $z$, using the identification
\begin{equation}\label{split:glue}
 w=w_d(z)=z\left(1-\frac{d}{z}\right)^{1-t}
\end{equation}
on a fixed annulus. Here we take the branch for which $w_0(z)=z$.
Since $w_d$ converges smoothly to the identity on a slightly larger
annulus, it is one-to-one on the closed annulus for small $d$.
Interpolating between $w_d$ and the identity by a cutoff gives a smooth
trivialization of the compactifications $X_d$ with $X_0=X$. We leave
the developing map unchanged on the exterior.

If $q$ is a branch point of local degree $k\geqslant2$, choose
coordinates so that $\mathrm{dev}_0(w)=w^k$. Let $t=\frac{k-1}{k}$ and
on the new disk let
\[
 \mathrm{dev}_d(z)=z^{k-1}(z-d).
\]
On the annulus this is $w_d(z)^k$. Since
$\mathrm{dev}'_d(z)=kz^{k-2}(z-td)$, for $d\ne0$ we have a simple
branch point at $td$ and the total branching order is unchanged.

If $q$ is a cusp, let $w=\exp(2\pi i\,\mathrm{dev}_0)$ with peripheral
translation one. For any $0<t<1$ let
\[
 \mathrm{dev}_d(z)=\frac{1}{2\pi i}
 \big(t\log z+(1-t)\log(z-d)\big).
\]
For a sufficiently small disk the image lies in the upper half-plane,
and $\exp(2\pi i\,\mathrm{dev}_d)$ agrees with~\eqref{split:glue} on
the annulus. For $d\ne0$
the punctures $0$ and $d$ have peripheral translations $t$ and $1-t$,
respectively. Since
\[
 2\pi i\,\mathrm{dev}'_d(z)=\frac{z-td}{z(z-d)},
\]
the only new branch point is a simple branch point at $td$.

\begin{lemma}\label{local}
Let $\omega_d$ and $E(d)$ be the differential and its energy on $X_d$
as in the previous subsection. In the logarithmic case
suppose that $q$ is distinct from the two chosen punctures. If $E(d)$ has
a local maximum or minimum at $d=0$, then $\omega_0(q)=0$ and $E(d)=E(0)$
for all sufficiently small $d$.
\end{lemma}

\begin{proof}
The compactifications form a smooth family through $d=0$. Hence the
harmonic representatives and their energies depend smoothly on $d$ by
the scalar Poisson equation. In the logarithmic case we first subtract
the two fixed singular parts with cutoffs on the exterior and normalize
the remaining potential to have mean zero.

Write $\omega_d=f_d(z)\,dz$ on the new disk and let $p=td$ and
$a=t(1-t)d$. We will show that
\begin{equation}\label{split:variation}
 \partial_d E=\mp\pi a f_d(p)^2,\qquad
 \big|\partial_{\bar d}\big(f_d(td)\big)\big|\leqslant C|a f_d(p)|,
\end{equation}
where the minus sign is for the ordinary energy and the plus sign is
for the logarithmic energy. Here $\partial_d$ and $\partial_{\bar d}$
denote the complex derivatives in the parameter.

Since the change of coordinates in~\eqref{split:glue} is holomorphic in
$z$ and $d$, differentiating $\omega_d$ with respect to $\bar d$ in the
two charts gives a holomorphic differential $\beta$ on $X_d$. In the
logarithmic case the residues and the two poles are fixed, so $\beta$
is again holomorphic. To differentiate with respect to $d$, observe that
the velocity in the new disk for fixed $w$ is
\[
 -\frac{\partial_d w_d}{\partial_z w_d}
 =(1-t)\frac{z}{z-p}.
\]
Thus $\partial_d\omega_d$ on the exterior and
\[
 \partial_d\omega_d+d_z\left((1-t)\frac{z f_d(z)}{z-p}\right)
\]
on the disk agree on the annulus by the chain rule. They give a meromorphic
differential $\eta$ with only possible pole at $p$ and principal part
$d_z\big(\frac{a f_d(p)}{z-p}\big)$.

For each cycle $\gamma$ on the exterior avoiding the poles, we have
\[
 \int_\gamma(\eta+\bar\beta)
 =\partial_d\int_\gamma(\omega_d+\bar\omega_d)
 =2\partial_d\operatorname{Re}\int_\gamma\omega_d=0.
\]
Both differentials are regular at the fixed poles since the residues are constant.
The cycles on the exterior generate the homology of $X_d$ and $\eta$ has zero
residue at $p$. Hence $\eta+\bar\beta=dU$ on $X_d\setminus\{p\}$. Near $p$,
$U=\frac{a f_d(p)}{z-p}+O(1)$. For any holomorphic differential $\varphi$
on $X_d$, writing $\varphi=g(z)\,dz$ on the disk, Stokes' theorem gives
\begin{equation}\label{split:stokes}
 \int_{X_d}\bar\beta\wedge\varphi
 =-\lim_{\varepsilon\to0}\oint_{|z-p|=\varepsilon}U\varphi
 =-2\pi i a f_d(p)g(p),
\end{equation}
since $\eta\wedge\varphi=0$. Take $\varphi=\beta$. By the mean value
inequality on a disk of fixed radius about $p$,
\[
 |g(p)|^2\leqslant C\left|\int_{X_d}\bar\beta\wedge\beta\right|
 \leqslant C'|a f_d(p)g(p)|.
\]
As $p=td$ depends holomorphically on $d$, we have
$g(p)=\partial_{\bar d}\big(f_d(td)\big)$, proving the estimate.

For the ordinary energy, $E=i\int_{X_d}\omega_d\wedge\alpha$.
The class of $\alpha$ is fixed and the derivative of the class of
$\omega_d$ with respect to $d$ is $-[\bar\beta]$ by the period calculation.
Thus by~\eqref{split:stokes} with $\varphi=\omega_d$,
\[
 \partial_d E=-i\int_{X_d}\bar\beta\wedge\alpha
 =-\frac{i}{2}\int_{X_d}\bar\beta\wedge\omega_d=-\pi a f_d(p)^2.
\]
For the logarithmic energy, $\beta=0$ since $X_d$ is a sphere. Hence
$U$ is meromorphic. On the exterior, differentiating
$2d_z u=\omega_d+\bar\omega_d$ gives $U=2\partial_d u$ up to an
additive constant. The cusp coordinates at the two chosen punctures
are fixed. Summing the residues of $U\omega_d$ gives
\[
 0=a f_d(p)^2+2\sum_j a_j\partial_d u_j,
\]
since $\sum_j a_j=0$. This proves the other sign in~\eqref{split:variation}.

Differentiating the first equality in~\eqref{split:variation} with respect to
$\bar d$ and using the estimate there, we have
\[
 |\Delta E|=8\pi |a f_d(p)|\,|\partial_{\bar d}(f_d(td))|
 \leqslant C |a f_d(p)|^2\leqslant C' |d|\,|\nabla E|.
\]
Thus $E$ satisfies $\Delta E+\boldsymbol{b}\cdot\nabla E=0$ with bounded
coefficients, by taking $\boldsymbol{b}=-\frac{\Delta E}{|\nabla E|^2}\nabla E$
where $\nabla E\ne0$ and $\boldsymbol{b}=\boldsymbol{0}$ elsewhere.
Indeed, the inequality gives $\Delta E=0$ wherever $\nabla E=0$.
By the strong maximum principle with bounded measurable drift, a local extremum at $0$ implies that
$E$ is constant near $0$. By~\eqref{split:variation}, $f_d(td)=0$ for
all small $d\ne0$. Letting $d$ tend to zero gives $\omega_0(q)=0$.
\end{proof}

\subsection{Compact families of branched metrics}\label{compactfamily}

We give an argument which also applies when two cusps come together
in Section~\ref{one}. Consider a non-empty family of branched metrics of
fixed topological type and positive total branching order with labeled
punctures. Suppose that at each metric we can split a branch point as in
Subsection~\ref{sec:splitvar}, staying in the family for all sufficiently
small $d$. Suppose also that every sequence, up to changes of marking,
has a subsequence whose conformal compactifications converge smoothly
and for which one of the following holds.
\begin{enumerate}
\item The labeled punctures remain distinct, the limit is in the family and
the cusp coordinates converge up
to factors of modulus one.
\item Two punctures coalesce at a cusp of a limiting metric. For some
$0<t<1$, all sufficiently small splittings of this cusp with $d\ne0$
belong to the family. In genus zero, the logarithmic energy tends to
$-\infty$ if either chosen puncture is one of the two, and otherwise
converges to the logarithmic energy of the limit.
\end{enumerate}
We claim that no such family exists.

If $h=0$, fix two punctures and take a maximizing sequence for the
logarithmic energy. In either case the limit has energy equal to the
supremum, since convergence to $-\infty$ is impossible. Split a branch
point in (1) or the limiting cusp in (2). By Lemma~\ref{local},
$\frac{d\zeta}{\zeta}$ vanishes at the point being split, a contradiction.

Suppose that $h\geqslant1$. We successively minimize the energies of
the harmonic representatives of an ordered integral basis of
$H^1(X;\mathbb Z)$. At the $j$-th step consider all ordered $j$-tuples
extending to a basis and realizing the preceding $j-1$ minima. Along a
minimizing sequence the Hodge norms of these classes are bounded. In
convergent markings the Hodge norms converge to a positive definite
norm. Thus only finitely many lattice vectors can occur in each position.
Passing to a subsequence, the tuple is constant and still extends to a
basis on the limiting compactification.

Split a branch point in (1) or the limiting cusp in (2) and transport
the tuple. The first energy has a minimum at $d=0$ since its limiting
value is the infimum and the splittings with $d\ne0$ belong to the
family. Lemma~\ref{local} implies that it is constant near $0$ and
that the differential vanishes at the point being split. Thus the
second energy also has a local minimum there if $j\geqslant2$. Continuing
up to the $j$-th energy gives the required minimum at some $d\ne0$,
hence in the family.

At the last step all the differentials of the basis therefore vanish
at the same point $p$ of the limiting compactification $X$. The harmonic representatives of the basis span the space of real harmonic
one-forms. Since a holomorphic differential is recovered from its real part by
$\alpha\mapsto\alpha+i*\alpha$, every holomorphic differential on $X$
vanishes at $p$. But $h^0(\mathcal O_X(p))=1$, since a non-constant
meromorphic function with only a simple pole would have degree one.
By Riemann--Roch, $h^0(K_X(-p))=h-1<h$, a contradiction.

\begin{proposition}\label{firstdecomp}
There is a decomposition with sum of areas $\mathcal I$ in which each
non-constant component is an ordinary uniformization after filling its
identity ends and each constant component is a pair of pants.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{firstdecomp}]
Among the decompositions given by Proposition~\ref{min} with sum of
areas $\mathcal I$, choose one with the largest number of cuts. Among
these choose one with the largest number of identity ends, counting all
the ends of the constant components. Since the restriction to a constant
component tends to the identity on every fixed word, we can further cut
such a component into pairs of pants. By maximality each constant component is
already a pair of pants.

Suppose that after filling the identity ends a non-constant component has
positive total branching order. Fix the cuts, the identity ends and the
type, area and orientation of each component, as well as the limiting
representations on all the other components. Consider the family of all
branched metrics on the chosen filled component whose holonomies occur
simultaneously with these representations and the given data. This
family is non-empty and by~\eqref{area} the total branching order is
fixed. Since splitting a branch point preserves the holonomy, the family
admits all the splittings at branch points in Subsection~\ref{sec:splitvar}.

We show that every sequence has a subsequence as in (1) above. Apply Subsection~\ref{compact}
to a sequence in the family. Changes of marking on the chosen component may
be made relative to all the ends, leaving the limiting representations
on the other components unchanged. By the diagonal argument of
Subsection~\ref{restr}, we obtain a decomposition with the old cuts and
all the newly pinched curves. We may place the forgotten points at
distinct regular points away from the nodes. Since the sum of the areas
is unchanged, maximality of the number of cuts implies that there are
no nodes.

The limiting map on the chosen component cannot be constant since its area
is positive. If an old cusp became an identity end, the number of
identity ends would increase with the cuts and the sum of the areas
unchanged. By the second maximality assumption all the ordinary cusps
persist. Their coordinates converge by Subsection~\ref{compact}, and the
limit belongs to the family. This contradicts the claim above.
\end{proof}

\section{Small peripheral holonomies}\label{sec:smallmarks}

Let $[\rho_i]\in\Omega$, and let $S$ be a component of the surface obtained by cutting
$\Sigma$ along a collection of disjoint, non-parallel essential simple closed curves. Suppose
that, up to conjugation, $\rho_i|_{\pi_1(S)}$ converges to the representation obtained by
filling some of the ends of $S$ and uniformizing the resulting surface $V$ by a complete
hyperbolic metric of finite area. We call the points of $V$ obtained by filling the ends of
$S$ the \emph{marked points}, and the remaining ends the \emph{ordinary ends}. In particular,
the image of a peripheral element corresponding to a marked point converges to the identity.

\begin{proposition}\label{prop:smallmarks}
Consider a non-empty collection of components as above. Suppose that
\begin{enumerate}
\item each ordinary end of a component in the collection is paired with an end of a component
in the collection, and
\item if two ordinary ends are paired, then the corresponding uniformizations have the same orientation.
\end{enumerate}
Then none of the components in the collection has a marked point.
\end{proposition}

At each finite index the images of the peripheral elements are hyperbolic since
$[\rho_i]\in\Omega$. The two ends of a cut may belong to the same component. We make no
assumption on the end paired with a marked point. We first prove two lemmas concerning a
single component $S$, without either of the assumptions in Proposition~\ref{prop:smallmarks}.

\subsection{The limiting directions}

Let $\Gamma$ be the uniformizing group of $V$. By conjugating by $z\mapsto-\bar z$ if
necessary, we may assume that the uniformization is positive. This conjugation preserves the
Frobenius norm $\|\cdot\|$. Denote the holonomy at a marked point and its lift of positive
trace by $B_i$, and put
\[
 2b_i=\ell(B_i),\qquad U_i=\log B_i,\qquad \delta_i=\|U_i\|.
\]
Then $U_i^2=b_i^2I$ and $0<b_i\leqslant\delta_i\to0$. For $\boldsymbol{v}\in\R^2$ put
\[
 N_{\boldsymbol{v}}=\boldsymbol{v}\boldsymbol{v}^{\mathsf T}
 \begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 Q_L(\boldsymbol{v})=\det(\boldsymbol{v},L\boldsymbol{v}).
\]
The $N_{\boldsymbol{v}}$ for $\boldsymbol{v}\ne\boldsymbol{0}$ are precisely the positive
nilpotent matrices, that is, those for which $I+N_{\boldsymbol{v}}$ is positive parabolic.
We have $\|N_{\boldsymbol{v}}\|=\|\boldsymbol{v}\|^2$ and
$\operatorname{Ad}(P)N_{\boldsymbol{v}}=N_{P\boldsymbol{v}}$ for $P\in\mathrm{SL}(2,\R)$.

We use Hedlund's theorem\,\cite{Hed} in the following form. If $[\boldsymbol{v}]$ is not a
parabolic fixed point of $\Gamma$, the orbit of $\boldsymbol{v}$ under the full lift of
$\Gamma$ is dense in $\R^2$. Indeed, for $G=\PSL$ and $N$ the upper unipotent subgroup,
taking the first column identifies $G/N$ with
$(\R^2\setminus\{\boldsymbol{0}\})/\{\pm1\}$. For $g$ with first column $\boldsymbol{v}$,
the $N$-orbit of $\Gamma g$ in $\Gamma\backslash G$ is non-periodic and hence dense since
$V$ has finite area. Its inverse image $\Gamma gN$ is dense in $G$ since the quotient map
is open. Projecting to $G/N$ gives the assertion. In particular, this applies to
each eigenvector of a hyperbolic element of $\Gamma$, since a hyperbolic and a parabolic
element with a common fixed point would contradict discreteness by conjugation.

Fix a base point, based generators and a path to each boundary component. We may push the
marked point along a loop by an isotopy fixing the base point and the other ends, adjusting
the final map in a collar to fix the boundary pointwise. Following the path to the moving
point shows that the push conjugates $B_i$ by a word representing the loop of the push up
to inversion after filling the point. Thus for each $P\in\Gamma$ a fixed push takes
\[
 U_i\longmapsto\operatorname{Ad}(P_i)U_i,\qquad P_i\to P,
\]
since the loop may avoid all other marked points. After filling the moving point, the
generators and the paths to all other ends are unchanged up to homotopy relative to the
endpoints. Each difference loop is therefore a fixed product of conjugates of powers of the
peripheral element. Thus the generator matrices change by $O(\delta_i)$ and the other
peripheral logarithms are conjugated by matrices $I+O(\delta_i)$ in local lifts. These
estimates are uniform near the limiting matrices for any finite set of fixed pushes.

Pass to a subsequence with $\frac{U_i}{\delta_i}\to L$. Let $E\in\Gamma$ be hyperbolic, with an
eigenbasis $\boldsymbol{v}_+,\boldsymbol{v}_-$ of determinant one, the first eigenvector
attracting. If $Q_L$ takes the sign $\sigma\in\{1,-1\}$ somewhere, we may first arrange
that $Q_L(\boldsymbol{v}_+)$ has this sign. Indeed, by Hedlund's theorem take $P$ such that
$Q_L(P\boldsymbol{v}_+)$ has this sign and push by $P^{-1}$. This changes $\delta_i$ by
bounded factors. Denote the new limiting direction again by $L$.

For any $\eta_i\to0$ with $\delta_i=o(\eta_i)$ and $\eta_i>0$, we can now push the point so
that the new norm is in $[\eta_i,C\eta_i]$ and the new logarithm lies in any prescribed
small cone about $-\sigma N_{\boldsymbol{v}_-}$. Indeed, in the eigenbasis the lower left
entry of $L$ is $Q_L(\boldsymbol{v}_+)$. Hence for fixed $m$ sufficiently large,
$\operatorname{Ad}(E^{-m})$ takes $L$ and the non-zero vectors of the closed cone into its
interior, increasing their norms by a factor greater than two. This remains true near
$E^{-m}$ and for initial directions near $L$. Fix a relatively compact neighborhood of the limiting generator
matrices on whose closure the conjugating matrix of this push stays sufficiently close to
$E^{-m}$ for these estimates to hold. Repeat the push until the norm reaches $\eta_i$
or the generators leave this neighborhood. Up to and including the stopping step, the
sum of the norms at the start of the successive pushes is at most $2\eta_i$ by geometric
growth. Thus the generators change by $O(\eta_i)$ and cannot leave the neighborhood
for large $i$. The norm therefore reaches $\eta_i$ in finitely many steps and is at most
$C\eta_i$ since the last conjugation is uniformly bounded.
The logarithms at all other marked points change by a relative error $O(\eta_i)$.

\begin{lemma}\label{lem:marksign}
Suppose that the uniformization of $V$ is positive. Then at each marked point every limit of
$\frac{U_i}{\delta_i}$ is a negative nilpotent matrix.
\end{lemma}
\begin{proof}
Otherwise $Q_L$ is negative somewhere. Indeed, $L$ is non-zero and traceless with $L^2$ a
non-negative multiple of $I$. For distinct eigenvalues $Q_L$ is indefinite, and
$Q_{N_{\boldsymbol{w}}}(\boldsymbol{v})=-\det(\boldsymbol{w},\boldsymbol{v})^2$.
The existence of such a direction is unchanged by a fixed change of base path.

\smallskip
\noindent\emph{Case (1).} $V$ has an ordinary end. Join it to the marked point by a simple
arc and base both peripheral elements along the arc. At the ordinary end write
$K_i\to I+N_{\boldsymbol{w}}$, with $\ell(K_i)=2k_i$. Take $\eta_i\to0$ with
$\delta_i+k_i^2=o(\eta_i)$. Choose $E$ as above with
$[\boldsymbol{v}_-]\ne[\boldsymbol{w}]$, possible since $\Gamma$ is non-elementary.
Push into a small cone about $N_{\boldsymbol{v}_-}$. The new $K_i$ has the same limit
and trace. Omitting the indices, we have
\[
 \operatorname{tr}(BK)=2\cosh k+\operatorname{tr}\big(U(K-I)\big)+O(\eta_i^2).
\]
Since $\operatorname{tr}(N_{\boldsymbol{v}_-}N_{\boldsymbol{w}})
=-\det(\boldsymbol{v}_-,\boldsymbol{w})^2<0$, the middle term is at most $-c\eta_i$
for some $c>0$. Hence $BK$ is elliptic. But up to inversion it represents the third
boundary of a regular neighborhood of the two ends and the arc, essential and non-peripheral
since $\chi(V)<0$. This contradicts total hyperbolicity.

\smallskip
\noindent\emph{Case (2).} $V$ is closed. Choose disjoint non-separating simple closed
geodesics $D,C$ on distinct handles. By an isotopy of the filled surface fixing the base
point, move the marks off $D$ and $C$. This leaves the based uniformization unchanged.
Join the marked point to $C$
by a simple path crossing $D$ once and otherwise missing both curves and the other marks.
Indeed, after cutting along both curves one can take disjoint arcs to one copy of $D$ and
from the other copy to $C$, with matching endpoints on $D$. Base all loops along the path
from a point before the crossing. Orient $C$ with the pair of pants determined by the path
and the marked point on its right. For these base paths denote the norm and the
limiting direction again by $\delta_i$ and $L$. The change of path conjugates $U_i$ by
a convergent sequence of matrices, so $Q_L$ still takes a negative value.

Write $D_i,C_i$ for the positive trace lifts with limits $D_0,C_0$. In an eigenbasis
$\boldsymbol{v}_+,\boldsymbol{v}_-$ of $D_0$ as above, the upper right entry of $C_0$ is
\[
 -\operatorname{tr}(C_0N_{\boldsymbol{v}_-})>0.
\]
Indeed, the lift of $D$ crossed by the path lies to the right of the oriented lift of $C$
reached by the path, since the intervening arc misses both geodesics. In coordinates in
which $C_0$ is diagonal and attracts towards infinity, $[\boldsymbol{v}_-]$ therefore has
coordinate $x>0$. The trace is a positive multiple of $(e^{-c}-e^c)x$, where $2c=\ell(C_0)$.

Take $j_i$ to be the integer part of $\frac{-\log\delta_i}{\ell(D_i)}$ and pass to a subsequence
with $\delta_i e^{j_i\ell(D_i)}\to\lambda>0$. For a fixed $P\in\Gamma$ push by $P^{-1}$,
denoting the resulting matrices by primes. Then
\[
 \frac{U_i'}{\delta_i}\to\operatorname{Ad}(P^{-1})L,\qquad
 D_i'=D_i+O_P(\delta_i),\qquad C_i'=C_i+O_P(\delta_i).
\]
Twist the path $j_i$ times about $D$. The third boundary of the resulting pair of pants
is simple and essential, being homotopic to $C$ after filling the point. Its trace, up to
sign, satisfies
\begin{equation}\label{eq:closedmark}
 \operatorname{tr}\big(B_i'(D_i')^{j_i}C_i'(D_i')^{-j_i}\big)
 \longrightarrow
 \operatorname{tr}C_0-\lambda\operatorname{tr}(C_0N_{\boldsymbol{v}_-})
 Q_L(P\boldsymbol{v}_+).
\end{equation}
Indeed, in converging eigenbases of $D_i'$ the lower left entry of $\frac{B_i'-I}{\delta_i}$
tends to $Q_L(P\boldsymbol{v}_+)$. Conjugation multiplies the upper right entry of $C_i'$
by $e^{j_i\ell(D_i')}$, and $j_i(\ell(D_i')-\ell(D_i))=O_P(\delta_i|\log\delta_i|)$.
By Hedlund's theorem and homogeneity, the negative values of $Q_L(P\boldsymbol{v}_+)$
are dense in $(-\infty,0)$. We may thus choose $P$ making the limit lie in
$(-2,2)$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:twomarks}
There is at most one marked point on $S$.
\end{lemma}
\begin{proof}
Suppose that there are two marked points. Base their peripheral elements along a simple
arc joining them and pass to a subsequence on which both normalized logarithms converge. By
Lemma~\ref{lem:marksign} both limiting directions are negative nilpotent, so both quadratic
forms are positive off one line. Choose $\eta_i\to0$ with both norms $o(\eta_i)$. Push
the points successively as above into small cones about negative nilpotent matrices with
distinct kernels, using hyperbolic elements with distinct repelling points. Each push
changes the other logarithm by a relative error $O(\eta_i)$. Thus the resulting logarithms
$U_1,U_2$ have norms between $\frac{\eta_i}{2}$ and $C\eta_i$, while $b_1,b_2=o(\eta_i)$. Hence
\[
 \operatorname{tr}(B_1B_2)
 =2+b_1^2+b_2^2+\operatorname{tr}(U_1U_2)+O(\eta_i^3).
\]
As in Case~(1) above, $\operatorname{tr}(U_1U_2)\leqslant-c\eta_i^2$ for some $c>0$.
The third boundary is again elliptic, a contradiction.
\end{proof}

\subsection{Reduction of the peripheral holonomy}

We first give a twist estimate which will also be used in Section~\ref{last}. Let $T,B$
be positive trace lifts of hyperbolic elements of half-lengths $t,b\to0$, with $T$ bounded
and $\operatorname{tr}(B^{-1}T)=2\cosh t'$. By a rotation diagonalizing the indefinite
quadratic form $Q_T$, with the second coordinate in the negative direction, we have
\[
 T=\begin{pmatrix}\cosh t&c\\ \frac{\sinh^2 t}{c}&\cosh t\end{pmatrix},
 \qquad c>0.
\]
Indeed, the mixed coefficient of $Q_T$ is the difference of the diagonal entries. If $T$
has a positive parabolic limit, $c$ tends to a positive number, since $-c$ is the negative
eigenvalue of $Q_T$.

Suppose $Q_T$ is negative on some eigenline of $B$. The real powers of $T$ act transitively
on the interval $Q_T<0$ in the projective line, as is seen in an eigenbasis of $T$. Hence
some $T^s$ takes this eigenline to the second coordinate line. Writing
\[
 B_s=T^sBT^{-s}=\begin{pmatrix}e^a&0\\v&e^{-a}\end{pmatrix},
 \qquad a=\pm b,
\]
we get $cv=2(\cosh t\cosh b-\cosh t')$ by taking the trace of $B_s^{-1}T$. Rounding $s$
to the nearest integer conjugates $B_s$ by a uniformly bounded matrix, since
$T^u=\cosh(ut)I+\frac{\sinh(ut)}{\sinh t}(T-\cosh t\,I)$ for $|u|\leqslant1$. Thus a
power of a Dehn twist about $T$ gives
\begin{equation}\label{eq:smallrecenter}
 \|\log B_{\mathrm{new}}\|
 =O\left(b+\frac{|\cosh t\cosh b-\cosh t'|}{c}\right),
\end{equation}
since $\log B_s=\frac{b}{\sinh b}(B_s-\cosh b\,I)$.

Assume now the hypotheses of Proposition~\ref{prop:smallmarks} and suppose there is a marked
point with peripheral element $B$. Besides pushing this point, we allow the following changes
of cuts and markings. Join the point to an ordinary end $K$ by a simple arc and let $H$ be
the third boundary of the resulting pair of pants. If the end opposite $K$ is ordinary, we
may replace the cut $K$ by $H$, attaching the pair of pants to the opposite side. We call
this a \emph{transfer}. We also allow twists about the attaching circle, which is $H$ before
a transfer and $K$ afterwards.

Fill only the moving point, keeping the other ends labeled. Fix on each resulting surface a
base point and based generators, and at each index keep the frame at this base point
throughout. We compute the holonomy in this frame by applying the current marking to
the based loops. A push or twist acts by precomposition of the marking.
For each possible component containing the point, prescribe its position and a
base path to it. Take lifts of the generators which together with the based loop at the
moving point generate the group before filling. We may use the standard surface generators.
Let $d_i$ be the maximum distance of the images of these lifted generators on all the
components in the collection from their prescribed limits, which factor through filling
all marked points. Use a Riemannian metric on $\PSL$ invariant under conjugation by
$z\mapsto-\bar z$, obtained by averaging.

The pairs of pants avoid the base points. In a transfer the copies of $H$ inherit the
respective labels of the copies of $K$, and $B$ keeps its pairing. After filling the moving
point the pair of pants becomes an annulus. We thus identify the filled surfaces by the
identity on the exteriors and a change of collars, using distinct collars also for two ends
of the same component. We return the point to its prescribed position by an isotopy relative
to the base points and the other ends. All these operations preserve the based homotopy
classes after filling the moving point.

\begin{lemma}\label{lem:markreduction}
Suppose that $\delta_i\to0$ and $d_i\to0$. After passing to a subsequence, by the above
operations we can arrange that the new values satisfy
\[
 \delta_i'\leqslant\frac{1}{2}\delta_i,\qquad
 d_i'\leqslant d_i+C\delta_i
\]
for some $C$ independent of $i$.
\end{lemma}
\begin{proof}
Passing to a subsequence, we may assume that the component containing the point is fixed. By a
reflection if necessary, we may assume that its uniformization is positive. By
Lemmas~\ref{lem:marksign} and~\ref{lem:twomarks}, this is its only marked point and we may
assume that $\frac{U_i}{\delta_i}\to-N_{\boldsymbol{v}}$, where $\|\boldsymbol{v}\|=1$.

If $[\boldsymbol{v}]$ is not a parabolic fixed point, Hedlund's theorem gives $P\in\Gamma$
with $\|P\boldsymbol{v}\|^2<\frac{1}{4}$. The fixed push by $P$ gives both estimates since
$\|\operatorname{Ad}(P)N_{\boldsymbol{v}}\|=\|P\boldsymbol{v}\|^2$.

Otherwise join the marked point to the corresponding cusp $K$. In the resulting pair
of pants choose three arcs from a common point to the three boundary components, disjoint
except at that point, so that the oriented boundary loops have product $BKH^{-1}=I$.
Here $H$ is oriented as a boundary of the exterior. Base the loops from the exterior
through the arc to $H$. This changes $\delta_i$ by bounded factors and takes $[\boldsymbol{v}]$ to a point over the same cusp. By a fixed push
we may therefore arrange, omitting the indices, that
\[
 B\to I,\qquad K\to I+N_{\boldsymbol{w}},\qquad
 \frac{\log B}{\|\log B\|}\to-N_{\boldsymbol{v}},\qquad
 [\boldsymbol{v}]=[\boldsymbol{w}].
\]
Write $H=BK$, $2h=\ell(H)$ and $2k=\ell(K)$. The lift $H$ has positive trace for large $i$.
By Lemma~\ref{lem:trace-gap}, $B,K$ cannot be the two ends of one cut, since then $H$ would
be a commutator with trace tending to two. As $N_{\boldsymbol{v}}^2=
N_{\boldsymbol{v}}N_{\boldsymbol{w}}=0$, we have
\[
 b=o(\delta_i),\qquad
 \cosh h-\cosh k=\frac{1}{2}\operatorname{tr}\big((B-I)K\big)=o(\delta_i).
\]

If $Q_H$ is negative on an eigenline of $B$, apply~\eqref{eq:smallrecenter} with $T=H$,
$t'=k$. Since $H$ has a positive parabolic limit, the new norm is $o(\delta_i)$.
Otherwise, in the rotated frame above for $T=H$, the two eigenlines of $B$ are spanned by
$(1,r_j)^{\mathsf T}$ with $|r_j|\leqslant\frac{\sinh h}{c}$. Write $u,w$ for the upper
right and lower left entries of $B$. In this frame the limit of $H-I$ is upper triangular
and the limiting direction of $\log B$ is a negative multiple of it. Thus $u<0$ for
large $i$. The eigenline equation gives $w=-ur_1r_2$. Hence
\[
 2(\cosh h\cosh b-\cosh k)
 =u\frac{\sinh^2 h}{c}+cw
 =u\left(\frac{\sinh^2 h}{c}-cr_1r_2\right)<0,
\]
since the two lines are distinct. In particular $b,h<k$.

Still assuming that $Q_H$ is non-negative on both eigenlines, enter the pair of pants
from the opposite component through the arc to $K$, keeping the same three loops at
their common base point. Thus we simultaneously conjugate $B,K,H$, possibly by an
unbounded matrix. The sign of $Q_H$ on the corresponding lines is unchanged since
the conjugating matrix has determinant one. On this side
$T=K^{-1}$ and $H^{-1}=TB^{-1}$. If $B\boldsymbol{y}=\lambda\boldsymbol{y}$, then
\[
 Q_H(\boldsymbol{y})=\lambda^{-1}Q_K(\boldsymbol{y})
 =-\lambda^{-1}Q_{K^{-1}}(\boldsymbol{y}).
\]
Thus unless $B,K$ commute, $Q_{K^{-1}}$ is negative on at least one eigenline of $B$,
since otherwise $K$ preserves both. Apply~\eqref{eq:smallrecenter} with $t=k$, $t'=h$.
If the opposite end is ordinary, $K^{-1}$ has a positive parabolic limit by the orientation
assumption. We again obtain a norm $o(\delta_i)$, now after a transfer. If the opposite end
is marked, the numerator in~\eqref{eq:smallrecenter} is $O(k^2)$ since $b,h<k$, and
$\frac{\sinh^2 k}{c}\leqslant\|K^{-1}-I\|\to0$. Thus both $B$ after twisting and the new
$H^{-1}$ tend to $I$. Replacing the cut $K$ by $H$ would give two marked points on that
component, contrary to Lemma~\ref{lem:twomarks}. Indeed, the unchanged exterior group
together with $B$ generates the new group, so filling both ends recovers the old
uniformization.

If $B,K$ commute, then $B=(K^{-1})^{\frac{b}{k}}$ since $h<k$. In the original frame $B\to I$
while $K$ has a non-trivial parabolic limit, so $\frac{b}{k}\to0$. On the opposite side
replacing $K$ by $H$ again gives two marked points if the opposite end is marked. If it is
ordinary, $B\to I$ in a positive nilpotent direction while $H^{-1}$ has the same limit as
$K^{-1}$, contradicting Lemma~\ref{lem:marksign}.

Finally, compare the prescribed generators in the cases giving a norm $o(\delta_i)$.
After filling the moving point the pair of pants becomes an annulus. Thus each prescribed
generator after filling has a representative in the exterior, the same before and after
the move. Take the twist supported on the side of the pair of pants, so that it fixes
these representatives. In a transfer between two ends of the same component we use the
common exterior with both collars removed.

On the side carrying the pair of pants, its attaching loop belongs to the exterior group.
Thus by van Kampen's theorem this group and the loop at $B$ based through the entrance
generate the group before filling. In these generators the difference between a prescribed
lift and its exterior representative is a fixed product of conjugates of powers of $B$,
since it becomes trivial after filling. We write these words in the fixed models before
applying the marking. Thus the twist exponent only enters in evaluating the words. The images
of the exterior generators are bounded and $B$ tends to $I$ in the frame of the corresponding exterior,
both before and after the move. Hence the conjugating words have bounded images in
each of these frames. In particular, returning to the prescribed base path gives
$\delta_i'=o(\delta_i)$. Comparing with the common exterior representatives, the errors
before and after the move are respectively $O(\delta_i)$ and $O(\delta_i')$, and are
zero on a side without the moving point. Including the preliminary push gives $d_i'\leqslant d_i+C\delta_i$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:smallmarks}}

Suppose that there is a marked point. At each $i$, consider all choices of cuts and markings
obtained from the original ones by finite sequences of the above pushes, transfers and
twists, including the empty sequence, using the fixed models and frames. All the
representations have characters in $\Omega$, and the half-length
$b_i>0$ of the moving peripheral element is unchanged. Let $\delta_i^0$ and $d_i^0$ be the
values of $\delta_i$ and $d_i$ for the original choice, and let
$\varepsilon_i=\sqrt{\delta_i^0}$. Choose cuts and markings so that
\[
 \delta_i+\varepsilon_i d_i
 \leqslant\inf(\delta+\varepsilon_i d)+\varepsilon_i b_i
 \leqslant\delta_i^0+\varepsilon_i d_i^0+\varepsilon_i b_i.
\]
Here the infimum is taken over all the above choices at index $i$. Then $\delta_i\to0$ and
$d_i\leqslant\varepsilon_i+d_i^0+b_i\to0$. After passing to a subsequence the marked point
lies on a fixed component. Use the cuts at one term of this subsequence as reference.
Since the pairings of the labels are preserved, the identifications of the components can
be made to agree on the paired circles by isotopies in collars. They thus give a change of
marking of $\Sigma$, and the isotopies fix the base points and preserve the based holonomies.
The restrictions converge to the prescribed limits since the chosen lifts together with the
peripheral loop generate the corresponding groups.

We now apply Lemma~\ref{lem:markreduction} after pulling the restrictions back to the fixed
labeled models. The words used in the proof of the lemma to compare the prescribed lifts
with their exterior representatives are therefore independent of the preceding changes of
marking. By the above convergence, their images are uniformly bounded. The lemma gives
another choice with
$\delta_i'\leqslant\frac{1}{2}\delta_i$ and $d_i'\leqslant d_i+C\delta_i$. Hence
\[
 \frac{1}{2}\delta_i
 \leqslant\varepsilon_i(C\delta_i+b_i)
 \leqslant(C+1)\varepsilon_i\delta_i,
\]
where the last inequality follows from $b_i\leqslant\delta_i$. This contradicts $\delta_i>0$
and $\varepsilon_i\to0$, and proves Proposition~\ref{prop:smallmarks}.\qed

\section{Splitting a cusp}\label{one}

We call a non-constant component \emph{ordinary} if its limiting representation is the
holonomy of an ordinary uniformization after filling its identity ends. A decomposition with
sum of areas $\mathcal I$ is \emph{ordinary} if each non-constant component is ordinary and
each constant component is a pair of pants. By Proposition~\ref{firstdecomp}, there exists an
ordinary decomposition. Let $N$ be the maximal number of ordinary ends of an ordinary
decomposition. Here we count the two sides of a cutting curve separately and exclude the
filled points and the ends of the constant components. Since the number of cutting curves is
bounded in terms of the genus of $\Sigma$, $N$ is well defined.

\begin{proposition}\label{onesplit}
There is no decomposition of sum of areas $\mathcal I$ with the following properties.
\begin{enumerate}
\item One non-constant component, after filling identity ends, carries a metric of total
branching order one. All the others are ordinary or constant.
\item The total number of ordinary cusp ends, including those of the branched component, is
greater than $N$.
\end{enumerate}
\end{proposition}

In particular, let an ordinary decomposition have $N$ ordinary ends, and let $J$ be the
holonomy of one of the cusps. We cannot attach a pair of pants at this cusp so that the two
new peripheral holonomies converge to $J^t$ and $J^{1-t}$ for some $0<t<1$, keeping the other
components ordinary or constant with their ordinary ends unchanged. Indeed, by
Subsection~\ref{sec:splitvar}, splitting the cusp gives a metric with one simple branch point.
The Euler characteristic drops by one, so by~\eqref{area} the area is unchanged while
the number of ordinary ends increases to $N+1$. Here we base the three peripheral elements of the pair of pants along the seams and take
powers of $J$ using the real logarithm of its lift of trace two.

\begin{proof}[Proof of Proposition~\ref{onesplit}]
Suppose otherwise. Among all the decompositions satisfying (1) and (2), choose one with the
maximal number $N'$ of ordinary ends. Let $W$ be the branched component after filling the
identity ends, with its cusps labeled. By a reflection if necessary, we may assume that the
orientation on $W$ is positive. Fix the topological data and the limiting representations on
all the other components. Consider the family of complete metrics on $W$ of total branching
order one with these labeled cusps for which the holonomies of the positively oriented
developing maps arise as simultaneous limits with these representations. By construction,
the splitting at the branch point in
Subsection~\ref{sec:splitvar} with $k=2$ preserves this family.

We first show that the only possible degeneration of this family is the collision of two
cusps. For a sequence in the family, let $\nu$ be the number of curves pinched on $W$ as in
Subsection~\ref{compact}. By Subsection~\ref{restr}, we may place the previously filled points
away from the nodes and cut any constant components into pairs of pants without changing the
number of ordinary ends. Since the total branching order is one, by Subsection~\ref{compact}
we have the following three cases.

\smallskip
\noindent\emph{Case (1).} A non-constant component has a branch point. Then all the other
components of the limit of $W$ are ordinary, and there are no new identity ends. The new
decomposition has $N'+2\nu$ ordinary ends and one simple branch point. By the maximality of
$N'$, $\nu=0$, and the limit belongs to the family.

\smallskip
\noindent\emph{Case (2).} There is a new identity end on a non-constant component. After
filling this end we obtain an ordinary decomposition with $N'+2\nu-1$ ordinary ends. Since
$N'>N$, we have $\nu=0$. The holonomies of the disappearing cusp are positive parabolic
elements converging to the identity. In the diagonal argument of Subsection~\ref{restr}, take
the errors to be of smaller order than the norms of the differences of these elements from the
identity. Then, after passing to a subsequence, the normalized logarithms of the corresponding
hyperbolic elements converge to a positive nilpotent matrix. This contradicts
Lemma~\ref{lem:marksign}, which also applies when the filled surface is closed.

\smallskip
\noindent\emph{Case (3).} There is a constant component. Its Euler characteristic is $-1$, and
all the other components of the limit of $W$ are ordinary. If the constant component is a
once-punctured torus, the images of its two generators converge to the identity, contradicting
Lemma~\ref{lem:trace-gap}. Hence it is a pair of pants. Since $-\chi(W)\geqslant2$, we have
$\nu\geqslant1$. Counting the ordinary ends gives
\[
 N'+2\nu-3\leqslant N.
\]
It follows that $\nu=1$ and $N'=N+1$. Thus the limit consists of an ordinary surface $V$ and a
sphere with two of the old punctures attached to $V$ at a node.

\smallskip
We next show that, in Case~(3), the two punctures split the cusp of $V$ into two positive
widths. In the frame of the constant sphere, write the two positive parabolic elements as
$I+N_{\boldsymbol{v}}$ and $I+N_{\boldsymbol{w}}$. Then
\[
 \operatorname{tr}\big((I+N_{\boldsymbol{v}})(I+N_{\boldsymbol{w}})\big)
 =2-\det(\boldsymbol{v},\boldsymbol{w})^2.
\]
Since the trace converges to two and its absolute value is at least two, the two elements
commute for all sufficiently large indices. In the frame of $V$, their product $J_i$ converges
to the non-trivial peripheral element $J$ of the cusp. Hence the two elements are $J_i^{t_i}$
and $J_i^{1-t_i}$ for some $0<t_i<1$. Passing to a subsequence, we may assume that $t_i$
converges to $t$.

We now keep the joining circle uncut. In the frame of $V$ the representations on $W$
converge to the extension of the holonomy of $V$ by $J^t$ and $J^{1-t}$. Indeed, the group
on the side of $V$ and the two peripheral loops based along the seams generate the group
of $W$. A twist about the joining circle conjugates the two powers by a power of $J_i$
and leaves them unchanged. The two powers converge since $J_i^s=I+s(J_i-I)$ in the
lifts of trace two. Applying Subsection~\ref{restr} to these generators in this one frame
gives a simultaneous limit with the prescribed representations on the other components.

We claim that $0<t<1$. Otherwise, interchanging the two punctures if necessary,
suppose that $t=0$. Filling the first puncture then gives the ordinary uniformization of
$V$, the other puncture having holonomy $J$. As in Case~(2), choose the approximations
in $\Omega$ so that the positive trace lift $B_i$ at the first puncture differs from
$J_i^{t_i}$ by $o(t_i)$. Then
\[
 \frac{\log B_i}{t_i}=J_i-I+o(1)\longrightarrow J-I.
\]
Since $J-I$ is positive nilpotent, this contradicts Lemma~\ref{lem:marksign} on
the component with the joining circle uncut. Thus $0<t<1$.
For this value of $t$ all sufficiently small splittings of the limiting cusp with $d\ne0$ have the above holonomy.
They therefore belong to the family, since the splitting leaves the holonomy on the
exterior unchanged and realizes the two prescribed powers on the new peripheral loops.

We verify condition (2) of Subsection~\ref{compactfamily}. By Hubbard and
Koch\,\cite[Section~8 and Theorem~9.11]{HK}, take plumbing coordinates at the node.
Let $z$ be a coordinate varying smoothly on the main component and centered at the
attaching point. On the three-pointed sphere take a coordinate $y$ with the punctures
at $0,1$ and the node at $\infty$. Using a multiple of $\frac{1}{y}$ at the node,
the plumbing relation becomes $z=d_i y$ with $d_i\to0$. Thus $z$ extends across
the disk after filling the punctures, placing them at $0,d_i$. This gives smooth
convergence of the compactifications.

For genus zero, write $d=d_i$, let $p_j,p_k$ be the punctures at $0,d$ and normalize
$J_i$ to be translation by one in converging frames. On the disk the function
\[
 2\pi\operatorname{Im}\mathrm{dev}+t_i\log|z|+(1-t_i)\log|z-d|
\]
is single-valued and harmonic across both punctures. It is uniformly bounded on
the outer circle by convergence on $V$, hence on the disk. The cusp coordinate
at $0$ has modulus $\exp(-\frac{2\pi}{t_i}\operatorname{Im}\mathrm{dev})$.
Dividing this modulus by $|z|$ and letting $z\to0$, and arguing similarly at $d$, we obtain
\[
 |q_j'(0)|=O\left(|d|^{\frac{1-t_i}{t_i}}\right),\qquad
 |q_k'(d)|=O\left(|d|^{\frac{t_i}{1-t_i}}\right).
\]
Both tend to zero, since $0<t<1$. In a converging affine coordinate with all
punctures finite the same vanishing holds, while the other cusp derivatives
converge up to factors of modulus one by Subsection~\ref{compact}. Thus
by~\eqref{logenergy} the logarithmic energy tends to $-\infty$ if either chosen
puncture is one of the two, and otherwise converges to the energy on $V$.
This verifies (2). In Case~(1) we have (1) of Subsection~\ref{compactfamily}.
The claim of that subsection now gives a contradiction.
\end{proof}

\section{Changing the cuts}\label{last}

Among the ordinary decompositions with $N$ ordinary ends, choose one with the minimal number
of constant pairs of pants. We will show that each ordinary end is adjacent to an ordinary
component. Throughout this section the limiting representations are simultaneous limits of
restrictions of representations in $\Omega$ and the sum of the areas is $\mathcal I$. In
particular, the limiting traces of simple closed curves lie outside $(-2,2)$, and
Lemma~\ref{lem:trace-gap} applies to the commutator traces as in Subsection~\ref{restr}.

\subsection{Constant pairs of pants}

We first recall a calculation for the Dehn twists about a common boundary component of two
pairs of pants. Let $b>0$ be its half-length. In an oriented frame diagonalizing its holonomy,
let
\[
 C=\begin{pmatrix}\cosh c+\eta&v\\ w&\cosh c-\eta\end{pmatrix},
 \qquad
 D=\begin{pmatrix}\cosh d+\kappa&V\\ W&\cosh d-\kappa\end{pmatrix}
\]
be the positive lifts of two boundary holonomies on opposite sides. In the four-hole sphere,
take the boundary of a regular neighborhood of the two ends and a seam joining them. Up to
sign, half the trace of the image of this curve under full twists is
\begin{equation}\label{eq:twistcuts}
 T(u)=\cosh c\cosh d+\eta\kappa+\frac{1}{2}(wV e^u+vW e^{-u}),\qquad u\in 2b\mathbb Z,
\end{equation}
where the choice of the seam determines the origin of $u$. The same formula holds if the seam
goes through a sphere with holes whose holonomy is diagonal. In this case we trivialize along
the seam and twist about the first boundary component crossed by it.

\begin{lemma}\label{lem:constantpants}
A sequence of restrictions of representations in $\Omega$ to a pair of pants converges to the
trivial representation in suitable frames if and only if the three boundary lengths converge
to zero and the product of the positive boundary lifts in the surface relation is $I$ for all
sufficiently large indices.
\end{lemma}
\begin{proof}
The necessity follows from convergence to the identity. Conversely, diagonalize the holonomy
of a longest boundary component of half-length $a>0$. For another boundary component of
half-length $b$, it follows from the product trace that the diagonal entries are $\cosh b\pm
O(a)$. Hence the product of the off-diagonal entries is $O(a^2)$. By a diagonal conjugation,
we may assume that both entries are $O(a)$, including when only one is non-zero. Thus both
generators converge to the identity.
\end{proof}

Passing to a subsequence, we may assume that for each constant pair of pants the boundary
holonomies either have a common fixed point on the ideal circle at every index or have none at
every index. We call the pair of pants \emph{reducible} in the first case and
\emph{irreducible} in the second.

\begin{lemma}\label{lem:diagonalpants}
At a fixed index, replace the representations on the reducible pairs of pants by their
diagonal parts, keeping the gluing parameters in the corresponding eigenframes. Then, up to
conjugation, the resulting representation is a limit of representations obtained from the
original one by changes of marking.
\end{lemma}
\begin{proof}
On each reducible pair of pants, take the common fixed point to be $\infty$. Then the
holonomies are of the form $z\mapsto e^{2u}z+\tau$. Conjugating by $z\mapsto e^{-T}z$ and
letting $T\to\infty$, we obtain their diagonal parts. For each hyperbolic boundary element, we
choose an eigenframe by translating its finite fixed point to zero and, if necessary,
interchanging the endpoints by $z\mapsto-\frac{1}{z}$. After rescaling, the finite fixed point
is multiplied by $e^{-T}$. In the ordered eigenframes the gluing matrices are translations
along the axis, possibly composed with the interchange of the endpoints. Since the interchange
reverses the direction of a translation, the change of the gluing parameter contributed by
this side is $\pm T$ in full length units.

Adding the contributions of the two sides, the total change on each edge is one of $0,\pm
T,\pm2T$, including when the edge is a loop. By recurrence of the integer multiples of a point
on a finite-dimensional torus, we may choose a common sequence $T\to\infty$ whose distances to
the integer multiples of each incident full length tend to zero. On each edge, compose with
full twists to cancel the change up to $o(1)$. Multiplying the matrices along paths in the
pairs of pants and across the finitely many gluings shows that the resulting representations
converge on generators in the indicated frames to the desired representation.
\end{proof}

By Lemma~\ref{lem:diagonalpants}, at each fixed index we may first compute on the diagonal
representations, allowing finitely many words, changes of frames and further integral twists,
and then approximate the result arbitrarily closely by representations in $\Omega$. We use
this observation both for strict trace inequalities and for prescribing limits. In particular,
even if a new cutting curve has trivial holonomy in the diagonal representation, we make the
cut on the approximating representations, where its holonomy is hyperbolic. Thus the
hypotheses on marked points in Section~\ref{sec:smallmarks} concerning the finite indices are
preserved.

In the rest of this section, let $D_t=\operatorname{diag}(e^t,e^{-t})$ for $t\in\R$.

\begin{lemma}\label{lem:pantsforest}
The graph of the reducible pairs of pants is a forest. Moreover, two boundary components of an
irreducible constant pair of pants can neither be identified with each other nor be joined by
a tree of reducible pairs of pants.
\end{lemma}
\begin{proof}
Suppose that the graph contains a simple cycle, possibly a loop. Joining successive seams
gives a simple closed curve intersecting each crossed boundary component once. In the diagonal
representation, its holonomy preserves the pair of endpoints of the first boundary element. If
it interchanges the endpoints, its trace is zero. Otherwise it commutes with the first
boundary element, contradicting Lemma~\ref{lem:trace-gap}. Both contradictions persist under
approximation.

It follows that each connected union of reducible pairs of pants is a sphere with holes.
Trivializing along a tree of seams, we may assume that all its peripheral holonomies are
diagonal in the same frame. In particular, their signed half-lengths sum to zero.

Suppose now that two boundary components of an irreducible constant pair of pants are joined
by such a tree. Close the seam between them by a seam in the tree, and let $F$ be the holonomy
of the resulting simple closed curve in the diagonal representation. Let $a,d>0$ be the
half-lengths at the two crossings and let $c$ be the third half-length. Write
\[
 F=\begin{pmatrix}u&v\\ w&z\end{pmatrix}.
\]
By the trace relation on the pair of pants, for suitable signs we have
\[
 \frac{1}{2}\operatorname{tr}(D_{\pm a}F D_{\pm d}F^{-1})
 =\cosh a\cosh d\pm(1+2vw)\sinh a\sinh d=\cosh c.
\]
Hence $\min(\sinh^2 a,\sinh^2 d)|vw|\to0$. In the trivialization along the seam in the tree,
changing the base point to the other crossing and reversing the curve replaces $F$ by $F^{-1}$
and preserves $vw$. Thus the trace of the commutator with the shorter boundary element is
\[
 2-4\min(\sinh^2 a,\sinh^2 d)vw\longrightarrow2,
\]
contradicting Lemma~\ref{lem:trace-gap}. The same argument applies to a direct identification,
in which case one may also apply Lemma~\ref{lem:trace-gap} to the boundary of the resulting
one-hole torus.
\end{proof}

\subsection{Irreducible pairs of pants}

\begin{lemma}\label{lem:irreduciblepants}
There is no irreducible constant pair of pants in the chosen decomposition.
\end{lemma}
\begin{proof}
Suppose otherwise, and let $P$ be such a pair of pants. Passing to subsequences, we fix the
choices of boundary components made below. Let $a>0$ be the half-length of a longest
boundary component of $P$. If there is a tree of reducible pairs of pants on the other
side, consider the entire tree. Orient the common axis so that the boundary element of the
tree adjacent to $P$ is $D_a$. Among the boundary components of negative signed half-length,
choose one of largest absolute half-length and denote its holonomy by $D_{-\beta}$. Since the
signed half-lengths sum to zero, we have
\[
 a\leqslant C_0\beta,\qquad |u|\leqslant C_0\beta
\]
for every signed half-length $u$ in the tree, where $C_0$ depends only on the topology. In the
case of a direct gluing, let $\beta=a$. By Lemma~\ref{lem:pantsforest}, the component on the
other side of the chosen boundary is different from $P$.

We claim that the end on the other side is an ordinary cusp of an ordinary component.
Otherwise we have the following two cases. We use the notation of~\eqref{eq:twistcuts},
twisting about the boundary component of half-length $a$.

\smallskip
\noindent\emph{Case (1).} The other component is an irreducible constant pair of pants. Let
$D$ be the holonomy of either of its two other boundary components in the common frame. Then
$d\to0$ and $\beta\kappa\to0$. Indeed, the two other traces converge to two and the product of
the positive lifts is $I$, so the product trace gives $\kappa\sinh\beta\to0$. By
irreducibility both off-diagonal entries of $D$ are non-zero.

\smallskip
\noindent\emph{Case (2).} The other end is a marked point of an ordinary component. By
Proposition~\ref{prop:smallmarks} applied to this component alone, the surface obtained by
filling the marked points cannot be closed. Join the marked point to an ordinary cusp by a
simple arc and let $D$ be the corresponding peripheral element of the cusp. After a reflection
if necessary, we may assume that the uniformization is positive. The restriction to this
component is unchanged up to conjugation by the replacement in Lemma~\ref{lem:diagonalpants}.
Thus we may apply Lemma~\ref{lem:marksign} to the original sequence. Passing to a subsequence,
the normalized logarithms of the marked holonomies converge to a non-zero nilpotent matrix.
Both eigenlines therefore converge to its kernel, the only invariant line of the limit. By a point push as in Section~\ref{sec:smallmarks}, we may choose the arc so
that this limit is different from the limiting fixed point of the cusp. Evaluating
$\det(\boldsymbol{y},D\boldsymbol{y})$ on the two eigenlines of the marked holonomy shows that
both off-diagonal entries of $D$ are non-zero for all sufficiently large indices. Again
$d\to0$. If $M$ is the positive lift of the marked holonomy, then
$\operatorname{tr}((M-I)D)\to0$ in the frame of the ordinary component. In the common
diagonal frame this trace is $2(\cosh\beta-1)\cosh d\pm2\kappa\sinh\beta$, so
$\beta\kappa\to0$.

\smallskip
In both cases choose the holonomy $C$ of one of the other two boundary components of $P$
so that $wV<0$. Indeed, by irreducibility the off-diagonal entries are non-zero, and
exchanging the two boundary components reverses their signs since the product of the two
lifts is $D_a$. By maximality of $a$, the product trace gives $\eta=O(a)$, so
$vw=\sinh^2 c-\eta^2=O(a^2)$. As $a=O(\beta)$ and $\beta\kappa\to0$, we obtain
\[
 \cosh c\cosh d+\eta\kappa\longrightarrow1,\qquad
 wVvW=O(a^2)(\sinh^2 d-\kappa^2)=o(1).
\]
Take $u\in 2a\mathbb Z$ nearest to $\log\big(\frac{-2}{wV}\big)$. Then $wVe^u\to-2$ and
$vWe^{-u}\to0$. Thus $T(u)\to0$ in~\eqref{eq:twistcuts}. In Case~(2) take the pair of pants
given by a regular neighborhood of the two ends and the arc joining them. Its third
boundary is essential and non-peripheral since the filled surface has negative Euler
characteristic. In either case, joining the two pairs of pants along the intervening tree
or directly and leaving the other identifications cut gives a sphere with at least four
holes. The curve surrounding the two chosen ends is therefore essential in $\Sigma$ by Subsection~\ref{restr}.
At each sufficiently large index, fix the above twist power before approximating as in
Lemma~\ref{lem:diagonalpants}. The strict inequality $|T(u)|<1$ persists, contradicting
total hyperbolicity and proving the claim.

Let $U$ be the ordinary component in the claim. After a reflection if necessary its
orientation is positive. In the common frame along the seam, the boundary elements
$D_a$ and $D_{-\beta}$ of the tree give $D_{-a}$ on $P$ and $D_\beta$ on $U$, respectively,
since the two sides of each cut have opposite orientations. For a direct gluing we use
the same convention with $\beta=a$.
Base the other two positive boundary lifts $B,C$ of $P$ so that $BC=D_a$ and write
\[
 B=\begin{pmatrix}\cosh b+\alpha&V\\ W&\cosh b-\alpha\end{pmatrix},
 \qquad
 \alpha=\frac{\cosh a\cosh b-\cosh c}{\sinh a}>0,
\]
where $a\geqslant b,c$. By the same sign change we may choose $B$ with $W>0$.
Indeed, interchanging the two paths replaces $(B,C)$ by $(C,D_a^{-1}BD_a)$.
Then $\boldsymbol{y}=(z,1)^{\mathsf T}$ with $z=\frac{\alpha+\sinh b}{W}>0$ is an
eigenvector of $B$ and
$\det(\boldsymbol{y},D_a\boldsymbol{y})=-2z\sinh a<0$.

In the frame of $U$, normalize the limit of $D_\beta$ to be translation by one.
A rotation tending to the identity makes the diagonal entries of $D_\beta$ equal,
since the derivative of their difference under rotation is non-zero at the limit.
In this frame
\[
 D_a=\cosh a\,I+\frac{\sinh a}{\sinh\beta}(D_\beta-\cosh\beta\,I)
\]
is bounded with equal diagonal entries and upper right entry
$\gamma=(1+o(1))\frac{\sinh a}{\sinh\beta}>0$. The determinant inequality is unchanged.
As in~\eqref{eq:smallrecenter}, a real power of $T=D_a$ takes the eigenline to the
second coordinate line, since both lines have negative determinant with their images
under $T$. Rounding the exponent to the nearest integer changes the conjugated matrix
by a bounded conjugation. Thus, since $B^{-1}T=C$, an integral twist about the
boundary of half-length $a$ gives
\[
 \|\log B_{\mathrm{new}}\|
 =O\left(b+\frac{|\cosh a\cosh b-\cosh c|}{\gamma}\right)
 =O(b+a\beta)\longrightarrow0.
\]
Dropping the subscript, we have $B\to I$. Since the ratios of all signed half-lengths in
the tree to $\beta$ are bounded, after passing to a subsequence all its boundary elements
converge to powers of the same parabolic element, as does $C=B^{-1}D_a$.

We now change the cuts on the sphere with holes consisting of $P$ and the intervening tree.
Here and in the following we leave all unused boundary identifications cut, even if several
boundary components are adjacent to the same component. If a proposed cut surrounds only one
boundary component, we use that boundary component itself.

Using the same joining seam, cut off the pair of pants containing the boundary adjacent to $U$
and the boundary corresponding to $B$, and attach it to $U$. Based along these seams, the two
new peripheral elements have product equal to the old peripheral element of $U$. Thus the end
corresponding to $B$ is marked and the third boundary replaces the old cusp with the same
limiting holonomy. Cut the remaining part of the sphere, if any, into pairs of pants. All its
based words converge to translations in a common parabolic group, so the lengths of the new
cutting curves tend to zero. Each remaining pair of pants can be made constant by contracting
these translations and taking a diagonal approximation, or by Lemma~\ref{lem:constantpants}.
The other components are unchanged. Filling the new marked point recovers the same ordinary
surface with the old cusp represented by the third boundary. Hence we obtain an ordinary
decomposition with the same sum of areas $\mathcal I$ and the same number $N$ of ordinary
ends, but with one fewer constant pair of pants, a contradiction.
\end{proof}

\subsection{Reducible pairs of pants}

\begin{lemma}\label{lem:ordinaryadjacent}
In the chosen decomposition, each ordinary end is paired with an end of an ordinary component.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:pantsforest} and~\ref{lem:irreduciblepants}, it suffices to exclude
a maximal tree of reducible pairs of pants adjacent to an ordinary cusp. Suppose such
a tree exists. Each boundary component of its sphere with holes faces an ordinary
component. Choose two boundary components with signed half-lengths $x,y$ in the
common diagonal frame, and put $r=-\frac{y}{x}$. Cut off a pair of pants containing both.
If we attach it across the first boundary, the peripheral element $J_i$ on that side
is replaced by
\[
 J_i^r,\qquad J_i^{1-r}.
\]
Indeed, the first boundary element of the tree is $J_i^{-1}$ and the second is $J_i^r$.
Attaching across the second boundary instead gives the same formula with $\frac{1}{r}$ in
place of $r$. The rest of the sphere, if non-empty, can be cut into pairs of pants
converging to the identity in the diagonal frame, since each new signed half-length
is a sum of finitely many signed half-lengths tending to zero. We take the cuts on
approximating representations as in Lemma~\ref{lem:diagonalpants}.

When the first boundary faces an ordinary cusp, $r$ cannot tend to $0$ or $1$ along
a subsequence. Otherwise one new end is marked and the other retains the old cusp
holonomy in the limit. Filling the marked point recovers the same uniformization,
so we have the same $N$ and one fewer constant pair of pants.

Keeping such a first boundary, suppose the second faces a marked point with
peripheral element $M_i\to I$. Since $\frac{1}{r}$ is bounded, attaching across the second
boundary gives $M_i^{\frac{1}{r}},M_i^{1-\frac{1}{r}}\to I$. Filling both ends recovers the same
uniformization, contradicting Lemma~\ref{lem:twomarks}.

Thus all boundary components of the tree face ordinary cusps. Their signed half-lengths
sum to zero, so we can choose two of opposite signs with $|x|\geqslant|y|$, fixing the
choice along a subsequence. Then $0<r\leqslant1$, and after passing to a further
subsequence $r\to t$ with $0<t<1$ by the preceding argument. Attaching across the first
boundary splits its cusp into two of relative widths $t$ and $1-t$, contradicting
Proposition~\ref{onesplit}.
\end{proof}

\subsection{Proof of Theorem~\ref{bow}}

There is at least one ordinary component. Otherwise, by Lemmas~\ref{lem:pantsforest}
and~\ref{lem:irreduciblepants}, the graph of the decomposition of $\Sigma$ would be a finite
tree all of whose vertices have valence three. By Lemma~\ref{lem:ordinaryadjacent}, each
ordinary end is paired with either an ordinary end or a marked point of an ordinary component.
By Proposition~\ref{min}, whenever two ordinary ends are paired, the orientations agree.
Applying Proposition~\ref{prop:smallmarks} to the collection of all the ordinary components,
we see that there are no marked points. Since $\Sigma$ is connected, there are no remaining
trees. Thus the limits on all the components are ordinary uniformizations of the same
orientation. This also holds when the collection of cutting curves is empty.

By continuity of the relative Euler class in the frame of each component and additivity of the
Euler class on $\Sigma$, we have
\[
 |n|=\sum_U-\chi(U)=-\chi(\Sigma)=2g-2,
\]
where the sum is over all the components of the cut surface. This contradicts
$|n|\leqslant2g-3$ and proves Theorem~\ref{bow}.\qed

\begin{remark}
For completeness, we show that $|n|\leqslant2g-2$ and that for $n=\pm(2g-2)$ the action is not ergodic.

First, take the one-vertex triangulation of $\Sigma$ obtained from the standard polygon and
straighten an equivariant map to $\HH$ on its $4g-2$ triangles. The signed area of the map is
$2\pi n$. Indeed, the pullback of the tangent plane bundle descends to $\Sigma$, and taking
the endpoints of rays identifies its circle bundle with the flat ideal circle bundle. The
assertion follows from the curvature formula for the Euler number with our sign convention.
One can apply the formula by smoothing the piecewise smooth map or by adding the curvature
integrals over the triangles, since the edge terms cancel. As the vertices lie in $\HH$, the
absolute area of each triangle is strictly less than $\pi$. Hence $|n|<2g-1$, which gives the
desired bound.

Next, choose a closed hyperbolic surface of genus $g$ and let $\varepsilon>0$ be less than
half the length of its shortest closed geodesic. Choose a second such surface with an
essential simple closed geodesic of length less than $\frac{\varepsilon}{2}$. For example, one
can glue hyperbolic pairs of pants with this prescribed boundary length, obtained by doubling
right-angled hexagons with three alternate side lengths prescribed. The two uniformizations
have Euler class $2g-2$ and their reflections have Euler class $2-2g$. The invariant subset
defined by the existence of an essential simple closed curve of translation length less than
$\varepsilon$ contains an open neighborhood of the second character.

We claim that the complement contains an open neighborhood of the first character. Triangulate
the first surface by small geodesic triangles. Fix the positions of representative lifted
vertices and extend equivariantly for nearby representations. The resulting triangles still
have positive orientation. By the cyclic ordering of the successive rays at each vertex the
angles sum to a multiple of $2\pi$, hence to $2\pi$ by continuity. Thus the triangles define
marked hyperbolic metrics with the prescribed holonomies. These metrics are arbitrarily close
to the original one in bilipschitz distance. Indeed, map corresponding triangles using
matching arclength parametrizations on their edges. To do this, cone the opposite side from a
vertex, using the same fractions of radial arclength in both triangles. In polar coordinates
this map has the form $(r,\theta)\mapsto(\lambda(\theta)r,\psi(\theta))$, where
$\lambda\to1$ and $\psi\to\mathrm{id}$ in $C^1$ by transversality of the opposite side to
the rays. In orthonormal polar frames its derivative for $r>0$ is
\[
 \begin{pmatrix}
 \lambda & \frac{r\lambda'}{\sinh r}\\[4pt]
 0 & \frac{\psi'\sinh(\lambda r)}{\sinh r}
 \end{pmatrix}.
\]
This converges uniformly to the identity. The same length bounds hold across the vertices by
continuity. Hence in a neighborhood of the first
character all marked lengths are bounded below by half their original values. This proves the
claim. The invariant subset and its complement therefore both have positive measure.
\end{remark}

\paragraph{Use of artificial intelligence.}
The authors used ChatGPT (OpenAI) to assist in exploring possible approaches to the problem, developing and checking the proofs, and preparing the manuscript. The main idea of using energy minimization and harmonic differentials was communicated to the authors by J.~Souto,\cite{S}. Human verification of the arguments and proofs in this manuscript is still pending. The authors will make available a human-written version of the paper once they have fully understood and verified its mathematical contents.

\end{document}